\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={PSPACE-hardness of generalized Oware with zero initial scores},pdfauthor={Yan Ru Pei},pdfkeywords={Oware, Mancala, computational complexity, quantified Boolean formulas}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries PSPACE-hardness of generalized Oware\\with zero initial scores}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25118517}\end{center}

\begin{abstract}
We prove PSPACE-hardness of deciding whether a specified player can force a win in generalized Oware. The number of pits is variable, seed counts are unary, both scores start at zero and the history is empty. Starting boards need not be reachable from a standard opening. The proof first encodes a quantified Boolean formula in a line game in which a single capture decides the winner. On the circular board the first player can take just under half the seeds in one backward chain. This leaves the line position just after its scheduled opening, with one extra seed for passing. Any delay lets the opponent disable the chain. Every play on the constructed boards ends in polynomial time without repeating a board. Adding a polynomial cutoff on consecutive moves without a capture gives a PSPACE-complete variant.
\end{abstract}

\section{Introduction}

In Oware a move distributes the seeds of one pit around two rows. If the last seed makes a pile of two or three on the other side, the mover may gain that pile and several more. A pit holding two seeds can be made safe against a later landing by a single extra seed passing through it. This interaction between the destination of a move and the pits along its route makes it difficult to arrange even a sequence of threats.

Dickey and Mader proved PSPACE-completeness for unary Kalah and asked about the complexity of Oware with a variable number of pits and unary counts \cite[Theorem~1.2 and Section~10]{dickey-mader-2026}. As they point out, a formulation must settle what happens when play cycles. We take the first recurrence of the same board with the same side to move to end play, with each player collecting their row. Feeding an empty opposing row is compulsory when possible. A capture that would clear the opponent's row is cancelled. Section~\ref{sec:circle} gives the full rules.

\paragraph{Result.}
Starting from a given board with both scores zero and the history empty, can a specified player force a strict majority of the seeds? We prove PSPACE-hardness for variable width and unary counts. North moves first. Hardness holds separately for deciding whether North can force a win and whether South can force a win. We allow arbitrary initial boards. On the boards we construct with zero scores, every play ends within $2n$ plies without repeating a board, where $n$ is the input length. Thus the reduction also works if each player collects their row after $n^2+10$ consecutive plies without a capture. With this cutoff the problem is PSPACE-complete. Without it, membership in PSPACE remains open here.

\paragraph{The line game.}
Our starting point is Dickey and Mader's reduction through Line Kalah \cite[Sections~2--3 and 5--9]{dickey-mader-2026}. We borrow the use of a line, threats timed by deposits from earlier pits, moves that record choices of literals, and a final test of a false clause. In Line Kalah, Bob can capture across the board from his own row and Alice can save a target by playing it. Here the two rows are placed end to end. Bob sows to the right, directly into Alice's pits, and wins when his final seed makes two or three there. Alice may always pass or sow to the right from a nonempty pit of her own and wins if Bob runs out of seeds without capturing. The unary winner problem for this game, Line Oware, is PSPACE-complete even with Bob to play.

\paragraph{Why the order of play matters.}
We reduce from the truth of a quantified Boolean formula. Each literal has a pit containing two seeds. Alice records a truth value by sowing from a separate pit to add a seed to the pit of the literal made true by her choice. Bob can force her to do this in quantifier order by arranging simultaneous threats. At a universal variable he can also dictate which of the two pits she protects. One difficulty is to prevent her from playing \emph{both} choices when Bob takes two moves to impose one value. We use the pit emptied by her first choice as a test. The other choice would put exactly one seed back there, letting Bob land his last seed there to make two.

For a true formula Alice must win even if Bob disregards this order completely. A move can bring forward many threats at once. Some such moves also make the threatened pits safe. We arrange the tests of the literals in separated groups, one per clause. Alice processes the formula in order on a selected set of replies and then protects the remaining pits, giving priority to the group Bob advances. To handle early attacks, she pairs each variable move still unused after the assignment phase with an earlier move that took its place. The pairing determines which clause receives priority when the delayed move finally occurs. This lets her meet all the deadlines without predicting Bob's choices.

\paragraph{Back to the circle.}
Bob plays North and Alice plays South. First we allow North to start one point short of a majority. A single capture then wins for North, while South wins by preventing captures until North runs out of seeds. Empty space keeps South from sowing back into North's row, so once North runs out, South cannot feed and collects the remaining seeds. A single remote seed lets South pass and prevents a capture from taking the entire opposing row. For the relation between initial scores and target scores in Kalah, see \cite[Appendix~F]{dickey-mader-2026}.

To start both players at zero we lengthen the first scheduled North move. Its seeds restore the line position on their way to a chain of South pits. North captures the chain and is now one point short of winning. The intended opening pit cannot receive any more seeds, so its landing pit is fixed. If North chooses another pit first, South empties the landing pit and keeps enough seeds out of reach to win, whatever the truth value of the formula. With the intended opening, South wins for true formulas and North for false ones under optimal play. Section~\ref{sec:transfer} gives the construction with a supplied lead and Section~\ref{sec:zero} shows how to earn it.

\section{Two winner problems}

All positions have nonnegative integer counts, written in unary, with an explicit entry even for an empty pit. A ply is a move by one player. All reductions are polynomial-time many-one reductions.

\subsection{Generalized Oware}\label{sec:circle}

We use the sowing direction, backward capture and compulsory feeding of Abapa \cite{abapa}. The Oware implementation in OpenSpiel \cite{spiel} provides precedents for custom positions with supplied scores, cancellation of a capture taking all opposing seeds and automatic adjudication of repetitions by collecting rows. We specify all conventions below.

The cyclic order is $S_1,\ldots,S_w,N_1,\ldots,N_w$, with $w\ge1$ part of the input. South owns the $S$ pits and North the $N$ pits. The scores $s_S,s_N$ are off the sowing path. The conserved total $T$ counts the seeds on the board and both scores. The input specifies the board, both scores and the side to move. History starts empty. We impose no restriction on how a position arose.

On a turn the player empties a nonempty pit of their own and distributes its seeds one at a time to successive pits, skipping the origin on every lap. If the opponent's row is empty the move must put a seed there. If the last seed lands in the opponent's row and leaves two or three seeds in its pit, form a chain starting there and proceeding backward through consecutive pits in that row holding two or three seeds each. Stop at the row boundary or the first count outside $\{2,3\}$. Transfer all seeds of the chain to the mover's score, with one exception. If this would take every seed in the opposing row, the sow stands and nothing is captured. The other player is now to move. There is no pass.

Check the following conditions in order at the start and after every ply.
\begin{enumerate}
\item A player with more than $T/2$ points wins immediately.
\item If the player to move has an empty row, the opponent collects all seeds on the board.
\item If the board together with the side to move has occurred previously, each player collects their own row.
\item If the opponent has an empty row and there is no move feeding it, the player to move collects all seeds on the board.
\end{enumerate}
Collection ends the game, with the seeds collected added to the scores. A strict majority wins and an equal split is a draw. For fixed $w,T$ there are finitely many boards, so these rules terminate play. A specified player wins the decision problem if they can force a win against every response. A draw does not suffice.

We also consider a separate \emph{capped} variant. After the four checks, if the last $n^2+10$ plies all occurred without a capture, end the game by collecting each row for its owner. Here $n$ is the explicit input length and the count of consecutive such plies starts at zero.

\begin{theorem}\label{thm:circle}
The generalized Oware winner problem is PSPACE-hard with both scores initially zero and North to move. This holds for either player specified, even on boards of odd total mass on which every play takes at most $2n$ plies and no board repeats. Hardness also holds with $B\ge1$ seeds on the board, $s_N=B-1$, $s_S=0$ and North to move, for either player specified. The capped variant is PSPACE-complete, with either scoring restriction sufficient for hardness.
\end{theorem}

\subsection{Line Oware}\label{sec:line}

Bob owns pits at coordinates $-J,\ldots,-1$ with counts $b_{-J},\ldots,b_{-1}$. Alice owns columns $0,\ldots,Y$ with counts $a_0,\ldots,a_Y$. Write $S_B$ for the initial sum of Bob's counts and $S$ for the sum of all initial counts. Take $J\ge 1$ and $Y\ge\max(0,S_B-1)$. The players alternate, with the initial mover specified.

\begin{itemize}
\item Bob must choose a nonempty pit $-j$ containing, say, $c$ seeds. He empties it and adds one seed at each of the next $c$ positions to the right. If his last seed lands on Alice's side and leaves two or three seeds there, he wins immediately. We call this a capture.
\item Alice may pass. Alternatively, she empties a nonempty column $x$ of size $c$ and adds one seed to each column from $x+1$ through $\min(x+c,Y)$, losing any excess.
\item If Bob's row is empty and he has not captured, Alice wins. This includes an initially empty row.
\end{itemize}
Bob's mass cannot increase. His last seed lands at $c-j\le S_B-1$, so his moves fit on the line. Call the prospective destination $c-j$ the \emph{aim} of a nonempty Bob pit. A deposit into that pit increases its aim by one. A landing in Alice's row wins for Bob exactly when the previous count there was one or two.

\begin{theorem}\label{thm:line}
Deciding whether Alice can force a win in Line Oware is PSPACE-complete, even with Bob to move.
\end{theorem}

For membership, use the potential
\[
 P(b)=\sum_{j=1}^J j b_{-j}.
\]
Each seed sown by Bob moves at least one unit closer to leaving his row or leaves it. Alice cannot change $b$. Thus there are at most $P(b_{\mathrm{initial}})\le J S_B$ Bob moves. Depth-first evaluation of the finite game tree uses polynomial space. There are no draws. We prove hardness in Sections~\ref{sec:layout}--\ref{sec:true}, then deduce Theorem~\ref{thm:circle} in Sections~\ref{sec:transfer} and~\ref{sec:zero}.

\section{Encoding a formula on the line}\label{sec:layout}

\subsection{Source problem}

We use PSPACE-completeness of truth for closed prenex Boolean formulas \cite[Theorem~4.3]{stockmeyer-meyer-1973}. In prefix order, Alice chooses existential bits and Bob chooses universal bits, each knowing the earlier choices. Alice wins when the matrix is true. Induction on the prefix gives the equivalence with truth.

We may take a conjunction of $m\ge 1$ clauses, each with three literals on three distinct variables. Indeed, form a Boolean circuit for the matrix with gates of fan-in at most two. Introduce an innermost existential variable for each gate output. Forbid every incorrect row of each gate's truth table by a clause, and require the final output to be true. For each fixed assignment of the original variables, this extension is satisfiable exactly when the old matrix is true. Delete tautologies and repeated literals. Replace a short clause $D$ by $D\vee z$ and $D\vee\neg z$ with a fresh innermost existential $z$, repeating as necessary. Constant cases can use three existential variables with one positive triple for true or all eight signed triples for false.

Finally insert unused existential variables so that universal indices differ by at least three. This adds at most two variables per gap and does not affect truth. Let $k\ge3$ be the resulting number of variables and $v$ the number of universals. A positive choice means true and a negative choice means false.

\subsection{Design of the position}

A \emph{flag} is an Alice pit representing one signed literal. It starts with two seeds. We call a pit \emph{protected} when it holds at least three seeds. A Bob landing there fails to capture. Alice's strategy for a true formula never empties a flag. Either of two large Alice pits, called \emph{writers}, can be played to protect the corresponding flag of a variable. A \emph{gate} is another two-seed pit. Threats to several gates at once will force a writer move.

Bob has a group of pits per variable followed by a group per clause, called a \emph{bank}. A bank has a separate Bob pit, called a \emph{readout}, for each record it tests. Its records are the three literal flags and a list of private two-seed pits called dummies. The same flag can be tested by many banks. Bob can advance a whole bank in unison. The number of dummies is chosen so that the difference between two and three unprotected literals decides whether Alice can reply in time.

\paragraph{Parameters.}
Set
\[
\begin{aligned}
 d&=4k, & u&=m(d-2), & R&=2k+u,\\
 F&=2d+2k+R+1, & g&=4(k+d)+16.
\end{aligned}
\]
There are $u$ dummies. The quantity $R$ bounds the number of assignment and repair steps in Alice's strategy. The gaps of length $F$ will keep short moves from affecting two banks. Set
\[
\begin{aligned}
 J&=v(2k+5)+(k-v)(k+2)+m(2d+1+k)+(m-1)F+v+k,\\
 C&=10(J^2+g+k+d+R+1),\qquad W=(u+12k+2)C .
\end{aligned}
\]
Bob moves first. To prescribe an initial aim $q$ at coordinate $-j$ we give the pit $j+q$ seeds.

\paragraph{Alice's columns.}
For variable $i=1,\ldots,k$, label $s$ denotes the column
\[
 x_{i,s}=(u+12(k-i)+s)C .
\]
The labels increase to the right, while the variables occur in reverse prefix order on Alice's row. Table~\ref{tab:alice} gives the special columns in one variable. The subscript $i$ is suppressed in the table.

\begin{table}[ht]
\centering
\begin{tabular}{clrl}
\toprule
Label & Role & Seeds & Effect of playing a writer\\
\midrule
2 & negative writer & $5C$ & covers labels 3 through 7\\
3 & $L$ gate, universal only & 2 &\\
4 & negative flag & 2 &\\
5 & positive writer & $5C$ & covers labels 6 through 10\\
6 & $H_2$ gate & 2 &\\
7 & $H_1$ gate & 2 &\\
8 & positive flag & 2 &\\
9 & $A_2$ gate, universal only & 2 &\\
10 & $A_1$ gate, universal only & 2 &\\
\bottomrule
\end{tabular}
\caption{Alice's variable columns. Both writers reach both $H$ gates. Only the negative writer reaches $L$, and only the positive writer reaches the $A$ gates. The negative writer sows through the positive writer's source.}
\label{tab:alice}
\end{table}

List the records of each bank in order of decreasing column, first its three flags, then its $d-2$ dummies. Assign the dummies, in order through the banks, to $uC,(u-1)C,\ldots,C$. For each flag, $L$ gate and dummy at $q$, put a \emph{donor} with $g$ seeds at $q-g$. Each flag has just one donor however many times it occurs. All unspecified columns hold three seeds, including unused gate locations. The row ends at $Y=S_B-1$, with $S_B$ determined by the following list.

\paragraph{Bob's variable groups.}
A filler $D$ is a pit of aim $W$, and $D^{k-1}$ denotes $k-1$ distinct such pits. List groups from left to right on Bob's row in prefix order. The groups, with subscripts $i$ omitted inside each display, are
\[
\begin{array}{ll}
\text{universal} & P\ D^{k-1}\ A_1\ A_2\ K\ D^{k-1}\ H_1\ H_2\ L,\\
\text{existential} & K\ D^{k-1}\ H_1\ H_2 .
\end{array}
\]
For clarity, $P_i$ and $K_i$ name pits, distinct from the potential $P(b)$. Give $P_i$ exactly $k+2-i$ seeds and give $K_i$ aim $-i$. Each $A,H,L$ pit is a \emph{timer} for the gate of the same name, with initial aim the gate column minus $i$.

\paragraph{Bob's remaining pits.}
Append the $m$ banks in clause order, inserting $F$ empty pits between successive banks. Each bank consists of
\[
 \underbrace{d\text{ ticks}}_{\text{loads }2d,\,2d-2,\,\ldots,\,2}
 \quad
 \underbrace{d+1\text{ readouts}}_{\text{in record order}}
 \quad k\text{ empty pits}.
\]
Each readout for column $q$ has aim $q-(k+d)$. After the banks put a \emph{monitor} $M_i$ for each universal in increasing order of $i$, with aim $x_{i,5}-i$. Finish with $k$ empty pits. Thus even a $K_i$ played without any previous deposits reaches every later pit except possibly some of the terminal $k$ pits.

The list has exactly $J$ pits. The terminal padding makes every $K_i$ load positive. All other prescribed nonempty pits also have positive load. There is a filler, so $Y\ge W$. In particular the prescription of Alice's row is consistent. We have
\[
 S_B\le J(J+W),\qquad
 \sum_{x=0}^Y a_x\le 3(Y+1)+10kC+g(3k+u).
\]
All parameters and the explicit unary output length are polynomial in the formula length, and the position can be written in polynomial time.

\subsection{Separation of destinations}\label{sec:separation}

Call the first use of a pit with a nonzero initial load its \emph{original} move. We call that pit live up to its original move. Later uses of the same pit are regenerated moves. A \emph{high} move is the original move of a filler, a gate timer, a readout or a monitor. We distinguish the original $K$ moves as a separate class. All other Bob moves are called short, including plays of initially empty pits. Call the gates, flags, dummies, writer sources and donor sources special columns.

\begin{lemma}\label{lem:separation}
An original timer, readout or monitor can land on no special column other than its intended target. A filler on its first use lands above all special columns. Every other Bob move ends below all special columns.
\end{lemma}
\begin{proof}
Fix a pit on Bob's row at coordinate $p$ and consider
\[
 \sum_{h<p} \min(b_h,p-h).
\]
A move at $h<p$ with $c$ seeds loses $\min(c,p-h)$ from the sum and adds back at most $\min(c,p-h-1)$. The sum therefore never increases and drops by at least one with every deposit at $p$. Its initial value is at most $J(J-1)/2$. In particular each pit receives fewer than $J^2$ deposits over the whole play.

It follows that regenerated and initially empty pits fire with fewer than $J^2$ seeds. An original $P_i$ or tick has at most $2d+J^2$ seeds. The endpoint of an original $K_i$ lies between $-k$ and $J^2$. All these endpoints lie below $C-g$, the lowest special column. For a high move other than a filler the endpoint lies in
\[
 [q-(k+d),q+J^2)
\]
for its target $q$. This contains no other special column, since $g>k+d$ and $C-g>J^2$. The filler bound follows from its initial aim.
\end{proof}

In particular, when Alice empties a donor she creates a hole that no Bob move can target. Emptying a positive writer is different. If the variable is universal, its monitor can punish her for leaving one or two seeds there later.

\section{A false formula lets Bob force a capture}\label{sec:false}

Bob takes any available capture. Otherwise he follows a winning strategy for the universal player in the formula game, using the schedule below. Before his final capture all scheduled moves stay on Bob's side. We say that a gate is \emph{due} when its live timer aims exactly at it. Unless Alice intervenes, Bob can capture there on his next turn if it holds two seeds.

\paragraph{Limits on arbitrary replies.}
There will be at most $2k+d$ Alice replies before Bob's final move. Each adds at most one seed to any given column. Hence any Alice move other than an original writer has length at most $g+2k+d<C$, including a reuse of a writer. An original writer can overshoot its nominal destination by at most $2k+d<C-g$. In particular a short Alice move can touch at most one of the gates, flags and dummies, even counting its emptied origin as touched. A writer touches these columns only in its own variable, as in Table~\ref{tab:alice}.

\paragraph{Variable moves.}
At stage $i$ the preceding $i-1$ moves of type $K$ have each passed through the new group. The only other possible scheduled moves so far are earlier $P$ moves, which stopped in their own groups. Thus $K_i$ aims at $-1$. If present, $P_i$ now has $k+1$ seeds, enough to reach its second $A$ timer and stop immediately before $K_i$.
\begin{enumerate}
\item At an existential variable play $K_i$. Both $H$ gates become due. Only a writer of this variable can touch both. Either choice protects exactly the flag of its sign. Bob reads the existential choice from this reply.
\item For a negative universal choice play $K_i$. Both $H$ gates and $L$ become due. Only the negative writer can touch all three.
\item For a positive universal choice play $P_i$. Both $A$ gates become due and force the positive writer. This protects the positive flag and both $H$ gates, and empties column $x_{i,5}$. Now play $K_i$. This makes $L$ due and brings $M_i$ exactly to $x_{i,5}$. Playing the negative writer to protect $L$ would put one seed in that empty column and allow an immediate capture by $M_i$. Every surviving reply must therefore touch $L$ by a short move, leaving all flags alone.
\end{enumerate}
These conclusions follow inductively. Each required reply leaves the gates, flags and writers of all later variables untouched, since even a short move touching $L$ cannot reach another variable. All dummies also remain untouched. Bob sees every existential choice in time for his later decisions.

\paragraph{Clause moves.}
If play has survived, choose a false clause. Its three flags and $d-2$ dummies all still have two seeds. Its readouts have each received exactly $k$ deposits and are $d$ short of their targets. Play its $d$ ticks in order. Within the bank, number pits from zero. Tick $r$, for $0\le r<d$, now holds
\[
 2d-2r+k+r=2d+k-r
\]
seeds. It ends at index $2d+k$, the last pad of the bank. Therefore every readout in this bank advances once per tick.

Even a previously unused writer can touch at most one of these $d+1$ records. The real flags are on distinct variables and the dummies are outside all writer ranges. Every other Alice move also touches at most one record. After $d$ replies some record is untouched and the corresponding live readout aims exactly at it. Bob captures. At all earlier stages a scheduled move remained available, so Bob's row could not have emptied prematurely.

\section{A true formula lets Alice survive arbitrary play}\label{sec:true}

Bob can start with a readout, revisit a pit, or use the variable groups in any order. We give Alice a strategy against all these possibilities. First we identify which gate threats can still matter. Next we specify how she assigns the variables and keeps the monitored columns safe. Finally we prove that every bank can be handled on time.

\subsection{Gate threats}

Say a pit is \emph{pristine from the left} at a given time if no high move strictly to its left has yet occurred. Alice's strategy will never empty gates or records, so protection of any such pit is permanent.

\begin{lemma}\label{lem:pristine}
Suppose Alice never empties a gate. If a live gate timer has an unprotected gate, it is pristine from the left. In that case the following are the only possible deposits into it.
\begin{itemize}
\item An $A$ timer of variable $i$ may have received seeds from earlier original $K_h$ moves with $h<i$, and from the original $P_i$.
\item An $H$ or $L$ timer of variable $i$ may have received seeds from original $K_h$ moves with $h\le i$.
\end{itemize}
Also, a pristine $P_i$ before its first move can have received at most $i-1$ seeds, all from earlier original $K_h$ moves.
\end{lemma}
\begin{proof}
The gate timers from left to right target strictly decreasing gate columns, with gaps at least $C$. A high move to the left of a gate timer is either a filler or an earlier gate timer. Even its least possible aim lies beyond the later gate. Its sow adds a seed there, protecting the gate.

Now take the prefix strictly to the left of a pristine pit in the variable groups. No filler or gate timer in that prefix has fired. Induct through the groups. Only the original $K$ moves from earlier groups can reach a $P_h$ or $K_h$ from outside its group. There are at most $h-1$ such deposits. An original $P_h$ therefore has at most $k+1$ seeds, stopping before $K_h$ at distance $k+2$. A regenerated $P_h$ or $K_h$ has at most $h-1\le k-1$ seeds and stops among the following fillers. The original $K_h$ reaches every later pit in the variable groups. This proves the induction, including a partial last group, and gives the asserted lists of deposits.
\end{proof}

\subsection{Alice's strategy}

The \emph{monitor region} is the final $v+k$ pits of Bob's row. We count certain Bob moves, called \emph{charges}, to index Alice's progress. She applies the following rules after each nonterminal Bob move.

\begin{enumerate}
\item If an original $P_i$ is pristine from the left when played and reaches at least its first $A$ timer, play the positive writer of $i$. Call this a $P$ reply. Do this even if a negative choice was already declared for $i$.
\item After a universal positive writer has been played, watch its emptied source while the original monitor is live with aim at or below the source. If Bob adds a seed there and the watch is still in effect after his move, empty the source. Call this a clearing.
\item A Bob move originating before the monitor region and requiring neither of these replies is a charge. On charge $i\le k$, process variable $i$.
\begin{itemize}
\item At an existential variable declare the value given by Alice's winning formula strategy on the declared history, and play the corresponding writer.
\item At a universal variable whose positive writer has already been played, declare positive and play the $L$ donor. Otherwise declare negative and play the negative writer.
\end{itemize}
These declarations never change. On later charges follow the record repair rule in Section~\ref{sec:banks}.
\item Pass on any remaining turn.
\end{enumerate}

Only a $P$ reply uses a universal positive writer. Each original writer and donor is used at most once as such. Record repairs use one donor for a still unprotected record, protecting it permanently. We check feasibility and timing next.

\paragraph{Ranges of Alice's moves.}
There are at most $J$ high moves. All other Bob moves end below every writer and donor by Lemma~\ref{lem:separation}. Alice has at most $2k$ writer moves, $k$ uses of $L$ donors and $2k+u$ uses of record donors. A clearing moves a single seed to the next ordinary column, as verified below. Thus before first use a strategy source gains at most
\[
 J+5k+u<C-g
\]
seeds. A donor reaches its own target and no other special column. A writer reaches all the prescribed columns, possibly increasing donor loads along the way, but misses the next grid location and its donor. In particular writers of distinct variables do not interact. These bounds and the single-seed clearing assertion can be used inductively, since they use only previous moves.

\paragraph{Monitored sources.}
Let $t$ be the number of original $K$ moves already made. A $P$ reply requires reaching the first $A$ timer at distance $k$. By Lemma~\ref{lem:pristine} this requires $k+2-i+t\ge k$ at that time. Hence $i\le t+2$ thereafter. Every original $K$ advances every live monitor, so a monitor still at or below the watched source requires $t\le i$. Thus a watched index satisfies
\[
 t\le i\le t+2.
\]
By the padding of the prefix, at most one universal lies in this interval.

A watch starts with the source empty. The only other writer reaching it is the negative one of the same variable. Alice never uses that writer after the positive one. Donors and single-seed clearings cannot reach a watched source. Only a high Bob move can add a seed there, and it adds exactly one. Consequently there is at most one required clearing, it moves just one seed, and it conflicts with neither a $P$ reply nor an original $K$. This proves the induction on the moves. At Bob's turn, if he can land his monitor on a used source, that source is empty. An unused source contains at least $5C$ seeds. Once a monitor overshoots it cannot come back, and a spent monitor can no longer target the source.

If a move originating before the monitor region requires a clearing, it must cross all live monitors and all dummy columns to reach a writer source. There are at most $k$ such moves. After $k$ of them any further such crossing would put every live monitor past its target. Moves starting within the monitor region cannot advance any bank.

\paragraph{Gates are safe.}
Every original $K$ is charged. If a live $H$ or $L$ timer could land on its unprotected gate, the $i$ deposits needed would require at least $i$ original $K$ moves by Lemma~\ref{lem:pristine}. By the reply to the $i$th charge the variable has been processed. Both writers protect both $H$ gates. At a universal variable either the negative writer protects $L$ or the $L$ donor does. Likewise a live $A$ timer at its unprotected gate would require an original $P_i$ reaching at least the first $A$ timer while pristine. The resulting $P$ reply already protected both $A$ gates. Here and below the reply to a deposit is available before Bob can use the new aim.

Alice empties only writers and donors, including clearings of used writer sources. By Lemma~\ref{lem:separation} and the monitor check, her only remaining risk is a bank readout landing on an unprotected record.

\subsection{Keeping the banks safe}\label{sec:banks}

Call a record \emph{outstanding} if it has fewer than three seeds. Keep track of all such records, even when a readout has been spent. Count each flag just once globally. Until and including the $k$th charge, a live readout can have received at most $2k$ deposits. There are at most $k$ charges and at most $k$ pre-monitor moves requiring a clearing. A move with a $P$ reply stops inside its variable group, and the monitor region is downstream of the banks. Thus no readout can have made up its deficit of $k+d$ at this stage.

At the end of the first $k$ charges, if reached, the declared values form a satisfying assignment. Alice's existential choices used only the declared prefix, which is a possible play against her formula strategy. The flag for every declared value is protected. A later $P$ reply can only help. Hence the following bounds hold at the start of the repair phase.
\begin{itemize}
\item At most $k$ real flags are outstanding globally.
\item Each bank has at most two outstanding real flags, hence at most $2+(d-2)=d$ outstanding records.
\item At most $k+u$ records are outstanding globally.
\end{itemize}
On each further charge Alice protects an outstanding record with its donor if any remain, passing otherwise. A donor for an outstanding record must still be unused. By charge $R=2k+u$ every record will be protected. The choice of record before then matters.

\paragraph{Which bank to help.}
Up through the first $R$ charges, a charged short move can advance readouts of at most one bank. Indeed its initial load was at most $2d$, or it was emptied previously. It has received at most $R+2k$ deposits. Besides the charges, at most $k$ moves with $P$ replies and $k$ pre-monitor moves requiring clearings can contribute. Thus its length is at most $F-1$. Label such a charge by the bank whose readouts it advances, if any. A short move affecting none is unlabelled. High moves have no label.

There may be original $K$ moves left after charge $k$. Call these \emph{late}. At that moment pair their named pits in any fixed order with the charges among the first $k$ that were not original $K$ moves. The counts agree since there are exactly $k$ original $K$ pits, and each original $K$ move is charged. Each late original $K$ move inherits the label, if any, of its partner. This pairing uses no knowledge of the order of future moves.

On each charge after the first $k$, take the first available option in this list.
\begin{enumerate}
\item An outstanding real flag of the labelled bank.
\item An outstanding dummy of the labelled bank.
\item Any outstanding real flag.
\item Any outstanding dummy.
\end{enumerate}
Skip the first two options for an unlabelled move. Break ties arbitrarily.

\begin{lemma}\label{lem:bank}
At the start of every Bob turn, each live readout of an outstanding record has received strictly fewer than $k+d$ deposits.
\end{lemma}
\begin{proof}
It suffices to consider turns after charge $k$ and before charge $R$. Fix such a readout. Its record has remained outstanding throughout.

\emph{Real flag.}
At most $3k$ deposits can come from the first $k$ charges, the pre-monitor moves requiring clearings and late original $K$ moves together. Every other deposit came from a charge in the repair phase. If it was a short move, its label gave priority to a real flag of this bank. If it was high, a real flag had global priority. In either case the reply protected a distinct real flag. The surviving flag shows that fewer than $k$ such repairs could have occurred. Thus the total number of deposits is less than $4k<k+d$.

\emph{Dummy in bank $b$.}
Any high move advancing this live readout would protect the dummy. This follows for fillers, gate timers and real readouts because their initial aims are above every dummy. An earlier dummy readout targets a strictly higher dummy by the global decreasing order, and its initial deficit is smaller than the gap. Monitors cannot reach a readout. A pre-monitor move requiring a clearing would also protect every dummy. Consequently each deposit other than an original $K$ deposit must come from a charged short move labelled $b$.

Let $a$ be the number of these short deposits among the first $k$ charges. Each of those $a$ charges has a distinct paired late original $K$ move bearing label $b$. Suppose $c$ of those paired moves have occurred. At least $a-c$ of the original $K$ moves remain unused. Counting the early short deposits and \emph{all} original $K$ deposits to date gives at most
\[
 a+k-(a-c)=k+c .
\]
Let $z$ count the short deposits after charge $k$. The $c$ paired moves already played and the $z$ additional short moves each caused the repair of a distinct record of $b$, since its dummy remained outstanding. There were at most $d$ such records at the boundary and one survives, so $c+z<d$. The total number of deposits is at most $k+c+z<k+d$.
\end{proof}

Therefore no live readout can capture an outstanding record. The gate and monitor arguments exclude all other captures. The potential must eventually empty Bob's row, and Alice wins. Together with the false-formula strategy and the polynomial size bound this proves Theorem~\ref{thm:line}.

\section{Transferring the line game with a supplied lead}\label{sec:transfer}

Take a Bob-first line instance with $S_B\ge1$, as in the reduction. Write $P$ for its initial potential. Use the following circular board size and seed counts:
\[
 B=S+1,\qquad z_0=Y+B,\qquad w=Y+(P+3)B+J+2 .
\]
Number South's columns from zero, so column $x$ is $S_{x+1}$. Place Alice's row in columns $0,\ldots,Y$, and put one extra seed at $z_0$. Place Bob's row in North's last $J$ pits, with $-j$ at $N_{w-j+1}$. Leave all other pits empty. North moves first and the history is empty. Set
\[
 s_S=0,\qquad s_N=B-1,\qquad T=2B-1 .
\]
The strict majority threshold is $B$. The initial scores make the first North capture decisive. The width is polynomial since $P\le J S_B$ and all line columns, including any trailing zeros, are explicit.

\begin{lemma}\label{lem:transfer}
If Alice can win the line game then South can force a win by collecting the board. If Bob can win the line game then North can force a win by capture. Under the respective winning strategies, play ends within $2P+2$ plies, with no repeated board and no cancellation of a capture.
\end{lemma}
\begin{proof}
Every pile has at most $B<w$ seeds. No move can lap the board. From $-j$, North ends at line coordinate $c-j$ for a pile of size $c$. A South move from $x$ feeds North exactly when its pile has size at least $w-x$.

\paragraph{South follows Alice.}
South makes the prescribed Alice moves in $0,\ldots,Y$. For a pass, South moves the extra seed one column to the right. A move in $0,\ldots,Y$ has at most $S$ seeds and ends at or before $Y+S<z_0$. Seeds sown beyond $Y$ by those moves are left permanently in place. North's first $w-J$ pits stay empty. All North moves therefore project to Bob moves and North deposits on South's side lie in $0,\ldots,Y$. The projection preserves the line position after each ply. Since Alice wins, no North move has a capturing landing. South has no capture either.

Through at most $P$ North moves there are at most $P+1$ South moves. The extra seed stays alone at a column at most $z_0+P+1\le w-2$, so the pass simulation is available. As long as North has seeds, South has no feeding obligation. When North empties its row, the single extra seed cannot reach North. Every other South pile has size at most $S$ and is at a column at most $Y+S$, with $w-(Y+S)>S$. South cannot feed and collects all $B$ seeds.

\paragraph{North follows Bob.}
Suppose instead that Bob can force a capture. North copies that strategy. To justify the projection for arbitrary South play, consider a prefix before the capture, with North's moves matched to the line so far. Each such move lowers the potential and deposits no seed past $Y$. There are at most $P$ such moves. Each South move can advance the rightmost occupied South column by at most $B$ as long as it stays on South's side. Inductively the rightmost occupied column is at most
\[
 z_0+(P+1)B=Y+(P+2)B<w-B .
\]
Indeed, this bound on the current position ensures that the next South move stays on that side, and there are at most $P+1$ South moves in the simulation. Some seed always remains past $Y$. Even if South plays the only occupied pit there, its first seed goes farther right.

It follows that every South move from a column at most $Y$ projects to Alice's corresponding move, and every other South move projects to a pass. Until the forced capture North's row cannot empty and South's row has the extra mass past $Y$. At the capture, the last seed makes two or three on South's side. Its backward chain is confined to $0,\ldots,Y$. A seed beyond $Y$ survives, so the capture stands and North wins immediately.

\paragraph{Termination checks.}
In either argument an interval containing a North move strictly decreases North's potential, since South never feeds North. Any nonempty interval without such a move is one South move, which empties its own nonempty origin without revisiting it. Hence even the board alone cannot repeat. This rules out an earlier stop for recurrence in both simulations. The bound on the number of North moves and alternation give the asserted horizon.
\end{proof}

\begin{proof}[Scored case of Theorem~\ref{thm:circle} and the space bound]
Compose the two reductions. South can force a win exactly for true formulas. North can force a win exactly for false formulas. Falsity is also PSPACE-hard since deterministic polynomial space is closed under complement. This proves both lower bounds, with no draw on the image.

The input length $n$ satisfies $n\ge w>P$, so $n^2+10>2P+2$. Neither winning strategy is affected by the cutoff. For an arbitrary capped input each capture removes at least one seed from the board. Hence there are at most $B$ captures, with at most $n^2+10$ capture-free plies in each of the at most $B+1$ intervening or end intervals. This is a polynomial bound for unary input. Depth-first minimax can store the whole current history, including the information needed to test repetition and the cutoff, in polynomial space.
\end{proof}

\section{Starting with both scores at zero}\label{sec:zero}

The first move can do two jobs. It can earn the lead used in Section~\ref{sec:transfer} and at the same time place the seeds needed for the line game. We arrange that the pit responsible for this move can never receive another seed. If North plays elsewhere, South can empty its intended destination.

\subsection{A prescribed first move on the line}

Prepend one unused existential variable to the normalized formula of Section~\ref{sec:layout}. This preserves truth and the spacing of universal variables. Make the line position for this new formula. Write $Y_0=S_B-1$ for the last column of Alice's row. The leftmost pit on Bob's row is now $K_1$ at $-J$. Its aim is $-1$, so it sows one seed in each of the other $J-1$ Bob pits.

If the formula is false, Bob's strategy in Section~\ref{sec:false} begins with this move. Indeed, no capture is available initially. Every original timer, monitor and readout aims short of its target, and by Lemma~\ref{lem:separation} it cannot reach another special column. Fillers aim above all special columns and the other moves end below them. Every nonspecial column on Alice's row holds three seeds. Thus the schedule begins with the existential move $K_1$. If the formula is true, Alice's strategy in Section~\ref{sec:true} already handles this opening. The position just after $K_1$, with Alice to move, is therefore winning for Alice exactly when the formula is true.

Append a column with four seeds at $Y=Y_0+1=S_B$ on Alice's row. No Bob move can reach it. A move there projects to a pass, and deleting this column after any other move gives exactly the old position after that move. All old moves and passes are still available. Thus this extension preserves the winner. Let $S$ denote the total mass of the extended line position, including the four extra seeds. Write $a_x$ for the extended initial loads on Alice's row. All are at least two.

\subsection{The circular board}

Define
\[
 L=\lfloor S/2\rfloor,\qquad r=S-2L,\qquad e=Y+L,\qquad z=Y+S+1 .
\]
Here $L\ge2$ and $r$ is zero or one. Use the same coordinates as in Section~\ref{sec:transfer}, with the last $J$ North pits at $-J,\ldots,-1$ followed by South columns starting at zero. Start with both scores zero, North to move and empty history. Set the following counts, leaving all other pits empty.
\begin{itemize}
\item Use Bob's initial row, replacing the $J-1$ seeds in $K_1$ by $J+e$.
\item Put $a_x-1$ seeds at each South column $0\le x\le Y$.
\item Put one seed in each column $Y+1,\ldots,e$, another $r$ seeds at $Y+1$, and one isolated seed at $z$.
\end{itemize}
Relative to the extended line position the new total is
\[
 T=S+(e+1)-(Y+1)+(L+r)+1=2S+1 .
\]
A majority requires $S+1$ seeds. Write $b'$ for the modified North row and choose
\[
 Q=\sum_{j=1}^J j b'_{-j},\qquad w=z+(Q+2)T+J+2 .
\]
Since $Q\le JT$, the board with all its empty pits has polynomial unary length.

\paragraph{Bounds for every play.}
Up to the first possible South move reaching North, all North seeds stay in the last $J$ pits until they leave the row. A sow has length at most $T<w$. Each North move decreases the potential of its row by at least one, and a capture adds nothing to that row. Hence North makes at most $Q$ moves before any such feed.

No North move deposits in $K_1$. Whenever played, it ends at $e$ and it can be played only once. The other $J-1$ North pits together start with $S_B-(J-1)$ seeds, gain $J-1$ when $K_1$ is played and can only lose mass otherwise. Hence every other North move ends at or before $S_B-1=Y_0$. In particular North never sows past $e$.

Just after North's $t$-th move, every occupied South column is at most $z+(t-1)T$. This holds initially since $z>e$. Given the bound, every candidate South sow ends at or before $z+tT\le z+QT<w$, proving the next step and ruling out even a first feed. The same bound applies when feeding would be compulsory. A seed originally at $z$ always stays beyond $e$, so South's row cannot be cleared by a capture. No capture is cancelled. Every interval containing a North move decreases North's potential, and a single South move empties its origin without revisiting it. Thus no board repeats. Unless North wins by majority, North empties its row and South collects the remaining seeds. Play takes at most $2Q$ plies.

\subsection{The two openings}

\paragraph{North starts at $K_1$.}
The sow adds one to each of the other $J-1$ North pits and to every South column from zero to $e$. The final $L$ columns of this sow now hold two seeds each, except that the first of them holds $2+r$. The backward chain takes exactly $2L+r=S$ seeds because column $Y$ now holds four. A count of three there would let the chain continue. The isolated seed prevents cancellation. The remaining $S+1$ seeds form precisely the extended line position after its ordinary $K_1$ move, together with the isolated seed. South moves next.

Until the next capture, moves from columns at most $Y$ project to Alice's moves with excess deposits discarded, and moves from larger columns project to passes. All North moves project to Bob's moves. A capturing landing in the line game gives North a majority here. Thus on a false formula North can force a win. On a true formula South plays Alice's strategy, advancing the isolated seed one place for each pass and leaving every other seed beyond $Y$ alone. A sow from the line part has at most $S$ seeds and ends at or before $Y+S<z$, so the isolated seed stays available. This prevents any further capture and South collects $S+1$ seeds.

\paragraph{North starts elsewhere.}
South moves the single seed at $e$ to $e+1$, then on each subsequent turn advances the isolated seed that started at $z$. The first reply is available since $K_1$ is still occupied and North cannot yet have a majority. Indeed, until $K_1$ is played the $L+r$ seeds originally in columns $Y+1,\ldots,e$ and the isolated seed are safe from ordinary captures. Counting also $L$ seeds still in $K_1$ gives
\[
 (L+r)+1+L=S+1
\]
seeds still on the board. The potential bound forces $K_1$ eventually to be played. Its destination $e$ has stayed empty, since $e+1<z$ and the other North moves end below $Y$. Its final seed makes one there, so no chain starts. Its last $L$ deposits now join the other protected seeds beyond $Y$. All $S+1$ are permanently out of reach. South wins on collection, regardless of the formula.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:circle}]
With both scores zero, truth reduces to South winning and falsity to North winning. The formula map has polynomial size and the two outcomes are exclusive. Since $n\ge w>Q$, the cutoff cannot affect any play on these boards. The space bound in Section~\ref{sec:transfer} applies also to inputs with zero scores.
\end{proof}

\paragraph{Remaining questions.}
The constructions use long empty stretches and allow arbitrary initial boards. They leave open hardness for positions reachable from a standard opening and a PSPACE upper bound for the general game without the cutoff.

\end{document}